\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt,headsep=12pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{23203F}
\definecolor{link}{HTML}{514098}
\usepackage[colorlinks=true,citecolor=link,linkcolor=link,urlcolor=link,
  pdftitle={Sharp exponent bounds for universal sums of powers of two odd bases},pdfauthor={Mo Li}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Sharp exponent bounds for universal\\[2pt]sums of powers of two odd bases\par}
\vspace{8pt}
{\large Mo Li}\hspace{.9em}{\small\color{ink}26 December 2026}
\end{center}
\begin{abstract}
For odd integers $k,m>1$, every positive even integer is a sum of distinct values $k^a+m^b$ with nonnegative exponents precisely for $(3,3),(3,5),(3,7)$ and their reversals. For each ordered pair, the least number of allowed second exponents is $k-1$. We give a finite test when this minimum is attained and classify the universal subsets using $k=3$ and $b\in\{0,1\}$. For any finite set of second exponents we prove a sharp stability inequality. A universal family with $(k-1)N+O(1)$ terms in its first $N$ rows must eventually use exactly $k-1$ terms per row.
\end{abstract}
\section{Universal pairs and their indispensable summands}

For odd integers \(k,m\ge3\), put
\[
 S(k,m)=\{(k^a+m^b)/2:a,b\in\mathbb Z_{\ge0}\}.
\]
Call a set of positive integers \emph{universal} if every positive integer
is a sum of a finite subset of it. Each numerical value is available only
once, even when it has several representations. Division by two converts
Sun's question about all positive even integers into universality.

Sun asked about \((3,7)\) in the first assertion of Conjecture~1(ii)
in OEIS A362861~\cite{pairSun}. The other assertion, concerning
\((3,5)\), imposes a nondivisibility condition that we do not address.
Kerr, Sun and Huang~\cite[Theorem~1.6]{pairKSH} prove that every \(S(k,m)\)
represents all sufficiently large integers. Their Example~1.1 proves
universality for \((3,5)\). The classification and its Lean proof appear in~\cite{pairRepo}.
For other proofs of \((3,7)\), see~\cite{pairLean,pairTurtle,mrtea,spencer}.
Krgrocon's \texttt{complete\_fixed}~\cite{pairLean} uses \(k-1\) columns
after an initial block. Smart-turtle's \texttt{powerParameters}~\cite{pairTurtle}
uses \(k-1\) offsets for eventual representation. We prove minimality for
each \emph{ordered} pair under universality, identify the indispensable
summands for \(k=3\) and \(b\le1\), and prove a sharp stability bound.
For equal bases with unrestricted exponents, see~\cite{pairComp}.

Write \(c_a=(3^a+1)/2\), \(d=(m-1)/2\) and
\[
 U_m=\{c_a,c_a+d:a\ge0\},\qquad
 V_m=\{c_a,c_a+d:0\le a\le2\}.
\]
Thus \(U_m\) uses just \(b=0,1\) in \(S(3,m)\).

\begin{theorem}\label{pairUniversal}
For \(k\le m\), the set \(S(k,m)\) is universal exactly for the pairs
\((3,3),(3,5),(3,7)\). In each case a subset of \(U_m\) is universal
if and only if it contains \(U_m\setminus V_m\) and at least one
of the indicated sets in the third column.
\[
\begin{array}{ccl}\toprule
m&V_m&\text{Minimal initial sets}\\ \midrule
3&\{1,2,3,5,6\}&\{1,2,3,5,6\}\\
5&\{1,2,3,4,5,7\}&\{1,2,3,4,5\},\ \{1,2,3,7\},\ \{1,2,4,7\}\\
7&\{1,2,4,5,8\}&\{1,2,4,8\}\\ \bottomrule
\end{array}
\]
Consequently \(U_3,U_5,U_7\) have precisely \(1,7,2\) universal
subsets, respectively.
\end{theorem}

\begin{proof}
If \(k\ge5\), only \(1\) is available up to \(2\).
If \(k=3\) and \(m\ge9\), only \(1,2\) are available up to \(4\).
These observations exclude all other pairs. Using only \(b=0\)
likewise misses \(4\) for each of the three surviving pairs.

We use the interval argument of Brown~\cite{pairBrown}.
If subset sums cover the integers from \(0\) to \(s\), adding a fresh
value \(x\le s+1\) extends coverage through \(s+x\), by adjoining the
translated interval. Each initial set in the table covers through its sum
by this test in increasing order. Each sum is at least \(13=c_3-1\).
For \(a\ge3\) the next two values are \(c_a,c_a+d\) in increasing order,
since \(c_{a+1}-c_a=3^a>d\), and \(\max V_m<c_3\).
Starting with coverage through \(s\ge c_a-1\), both additions pass the
test, and \(s+2c_a+d\ge c_{a+1}-1\) since \(c_{a+1}=3c_a-1\).
This proves sufficiency.

For necessity, the chosen initial values must represent \(1,\ldots,13\),
so they include \(1,2\). For \(m=3\), representing \(4\) forces \(3\),
and reaching \(13\) forces both \(5,6\). For \(m=7\), representing \(4\)
forces \(4\), and reaching \(13\) forces \(8\). For \(m=5\), omitting
\(7\) forces all five smaller values by their sum. If \(7\) is retained,
representing \(4\) requires \(3\) or \(4\). This gives the table and,
for \(m=5\), exactly \(1+3\cdot2=7\) choices.

Finally, for \(a\ge3\) the sum of \emph{all} distinct values before
\(c_{a+1}\) is
\[
 \sum_{i=0}^a(2c_i+d)-e_m
 = c_{a+1}-1+(a+1)(1+d)-e_m,
 \qquad(e_3,e_5,e_7)=(2,0,5).
\]
Here \(e_m\) removes the repeated initial value, if present.
The excess \((a+1)(1+d)-e_m\) is less than \(c_a\).
Indeed, at \(a=3\) the excesses are \(6,12,11\), all below \(14\),
and thereafter they grow by at most \(4\) while \(c_a\) grows by
\(3^a\). Omitting either value at index \(a\) therefore makes
\(c_{a+1}-1\) unreachable.
\end{proof}

\section{The minimum number of second exponents}

We now distinguish the two orders of the bases. Fix a pair
\[
 (k,m)\in\{(3,3),(3,5),(3,7),(5,3),(7,3)\}.
\]
For a finite nonempty set \(E\) of nonnegative integers put
\[
 U_{k,m}(E)=\{(k^a+m^b)/2:a\in\mathbb Z_{\ge0},\ b\in E\},
 \qquad h_a=(k^a+1)/2.
\]

\begin{theorem}\label{pairColumns}
The least cardinality of \(E\) for which \(U_{k,m}(E)\) is universal
is \(k-1\). The choice \(E=\{0,\ldots,k-2\}\) attains the minimum.
\end{theorem}

\begin{proof}
Suppose \(U_{k,m}(E)\) is universal. Representing \(h_n-1\) uses
only first exponents below \(n\). Counting even repeated values gives
\[
 k^n-1\le |E|\frac{k^n-1}{k-1}+n\sum_{b\in E}m^b .
\]
Divide by \(k^n-1\) and let \(n\) tend to infinity.

For sufficiency take \(E=\{0,\ldots,k-2\}\).
Theorem~\ref{pairUniversal} handles \(k=3\).
For the two remaining pairs, the distinct values at \(a=0,1,2\) are
\[
\begin{array}{clr}\toprule
(k,m)&\text{Initial values}&\text{Sum}\\ \midrule
(5,3)&1,2,3,4,5,7,13,14,16,17,26&108\\
(7,3)&1,2,4,5,8,14,17,25,26,29,38,41,44,65,122,125,146&712\\ \bottomrule
\end{array}
\]
Each entry is at most one plus the sum of its predecessors.
Thus the subset sums fill the integers from zero up to the indicated
sum, which is at least \((k^3+m^{k-2})/2\).
For \(a\ge3\) each row of \(k-1\) terms exceeds the preceding row,
since \(m^{k-2}-1<(k-1)k^{a-1}\). Starting with coverage through
\((k^a+m^{k-2})/2\), we may adjoin every value of row \(a\) by the
interval test. Their sum is at least \((k-1)k^a/2\), giving coverage
through \((k^{a+1}+m^{k-2})/2\) as required.
\end{proof}

\clearpage
\section{A sharp bound for variable row sizes}

Let \(A\subseteq U_{k,m}(E)\) be universal. Assign each value in
\(A\) to a single pair of exponents giving it. Let \(r_a\) count the
values assigned to first exponent \(a\), and put
\(K_N=\sum_{a=0}^{N-1} r_a\) and \(M=\sum_{b\in E}m^b\).

\begin{theorem}\label{pairSharp}
For every \(N\ge1\),
\[
 K_N\ge (k-1)N+\frac{k-1}{k+1}\sum_{a=0}^{N-1}|r_a-(k-1)|
               -2k\left(1+\frac{M}{k-1}\right).
\]
For each ordered pair the coefficient \((k-1)/(k+1)\) is best possible
over finite \(E\), even with an arbitrary additive constant depending
on \(k,m,E\). Either \(r_a=k-1\) for all sufficiently large \(a\),
or \(K_N-(k-1)N\to+\infty\).
\end{theorem}

\begin{proof}
For \(n\ge0\) put
\[
 D_n=k^{-n}\sum_{a<n}r_ak^a-1,\qquad
 D_n^-=\max\{-D_n,0\}.
\]
The target \(h_n-1\) uses only indices \(a<n\), each contributing
at most \(M\) to the sum of the terms \(m^b\). Thus
\[
 k^n-1\le\sum_{a<n}r_ak^a+nM,\qquad
 D_n^-\le k^{-n}(1+nM).
\]
Write \(x_a=r_a-(k-1)=kD_{a+1}-D_a\).
Using \(|x_a|\le k|D_{a+1}|+|D_a|\) yields
\[
 (k+1)x_a-(k-1)|x_a|
 \ge 2k(D_{a+1}-D_a)-2(k-1)(kD_{a+1}^-+D_a^-).
\]
Sum over \(0\le a<N\). The first term telescopes to
\(2k(D_N-D_0)\ge0\), while
\((k-1)\sum_{n\ge0}D_n^-\le k+kM/(k-1)\).
Division by \(k+1\) proves the bound. The dichotomy follows from
the integrality of the \(r_a\).

For sharpness take \(E=\{0,\ldots,2k-2\}\). Choose \(J\ge3\)
with \(k^J>m^{2k-2}\). For \(a<J\) take the distinct values with
\(b=0,\ldots,k-2\). They cover through \(h_J-1\) by
Theorem~\ref{pairColumns}, since larger indices cannot contribute
to these targets. Starting at \(a=J\), take all \(2k-1\) terms
in row \(a\), then the \(k-2\) terms with \(b=0,\ldots,k-3\) in
row \(a+1\). Repeat these choices in successive pairs of rows.

The rows starting at \(J\) are disjoint from all earlier rows used,
as \(m^{2k-2}-1<(k-1)k^a\) for \(a\ge J\) and
\(m^{k-2}-1<(k-1)k^{J-1}\). Each such row \(i\) lies in
\([h_i,2h_i)\) and contains \(h_i\). Starting with coverage through
\(h_a-1\), we can adjoin \(h_a\) and then the rest of its row by
the interval test. This extends coverage through \(2kh_a-1\ge
2h_{a+1}-1\). The next row extends it through at least
\(kh_{a+1}-1\ge h_{a+2}-1\). This proves universality.
Each successive pair contributes \(k-1\) to \(K_N-(k-1)N\)
and \(k+1\) to the absolute deviation sum, proving sharpness.
\end{proof}
\clearpage
\section{A finite test at the minimum}

The preceding estimate implies that with exactly \(k-1\) allowed
second exponents a universal set can omit only finitely many values.
For \(A=U_{k,m}(E)\) the second condition below is automatic, so
the first gives a finite test for the exponent set \(E\).

\begin{proposition}
Let \(|E|=k-1\), let \(M=\sum_{b\in E}m^b\), and choose an integer
\(J\ge1\) with \(k^J>(J+1)M\). For \(A\subseteq U_{k,m}(E)\) the
following two conditions together are equivalent to universality.
\begin{enumerate}
\item The values in \(A\) from rows \(a<J\) represent every integer
      from \(1\) through \(h_J-1\).
\item For every \(a\ge J\), all \(k-1\) values of row \(a\) belong to \(A\).
\end{enumerate}
\end{proposition}

\begin{proof}
The first condition is necessary since later rows begin at or above
\(h_J\). For \(a\ge J\) we have \(k^a>(a+1)M\), by induction.
If one value in row \(a\) is missing, then even counting all other
values in rows \(0,\ldots,a\) with multiplicity, twice their sum is at most
\[
 (k-1)\sum_{i=0}^a k^i+(a+1)M-k^a
 < k^{a+1}-1.
\]
Thus \(h_{a+1}-1\) cannot be represented.

Conversely the first condition forces \(0\in E\), since the value
\(1\) is necessary. For \(a\ge J\) we have
\((k-1)k^{a-1}>M\), so row \(a\) is disjoint from all earlier rows.
It contains \(h_a\) and lies in \([h_a,2h_a)\).
Starting with coverage through \(h_a-1\), adjoin \(h_a\), then the other
\(k-2\) terms. Coverage reaches at least \(kh_a-1\ge h_{a+1}-1\).
Induction completes the proof.
\end{proof}

\paragraph{Provenance.}
Mo Li directed the project. ChatGPT (OpenAI) developed the arguments,
performed computational checks using Python and drafted the text.
The cited Lean proofs cover the original cases and the classification of pairs. The deletion criterion, general exponent bound and stability theorem are proved here without formal verification.

\end{document}